\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=5.75in,textheight=8.75in,centering]{geometry}
\usepackage{microtype}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Counting partial Hadamard matrices at fixed quadratic width},
  pdfauthor={David A. Levin}
}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\cB}{\mathcal B}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dist}{\operatorname{dist}}

\title[Counting partial Hadamard matrices]{Counting partial Hadamard matrices\\
  at fixed quadratic width}
\author{David A.\ Levin}
\address{University of Oregon}
\email{dlevin@uoregon.edu}
\date{December 20, 2026}

\begin{document}
\nocite{CCB,dLL,OC23c,Davis,Eriksson,Lin}
\begin{abstract}
We give a uniform asymptotic formula for the number of labelled
\(M\times N\) partial Hadamard matrices when \(4\mid N\) and
\(N\ge KM^2\) for a sufficiently large absolute constant \(K\).
When \(N/M^2\to\lambda>K\), the term \(-\binom{M}{4}/(2N^2)\)
in the logarithm of the count contributes the factor
\(\exp(-1/(48\lambda^2))\). This gives the upper bound sought by
Codex, Claude and Banica for all sufficiently large fixed \(\lambda\).
We combine their local Fourier estimates with a bound on the largest
atom of a random Gram matrix. The key step in the induction on the
number of rows is to split off half the excess width above a quadratic cutoff.
\end{abstract}
\maketitle

\section{Introduction and main result}\label{sec:intro}

A partial Hadamard matrix is a sign matrix with pairwise orthogonal rows.
For positive integers \(M,N\), we count matrices with labelled rows
and columns, that is, the elements of
\[
 \cB_M(N,2)=\{H\in\{-1,1\}^{M\times N}:HH^{\mathsf T}=NI_M\}.
\]
Throughout this section \(N\) tends to infinity through multiples of
four, and \(M\) may depend on \(N\). We use the normalization of \cite{CCB},
\[
 F_{M,N}=2^{MN+(M-1)^2}(2\pi N)^{-M(M-1)/4}
       \exp\!\left(-\frac{M(M-1)(2M-1)}{24N}\right).
\]

\begin{theorem}[Main result]\label{thm:count}
There is an absolute constant \(K\) such that, uniformly as \(N\to\infty\)
with \(4\mid N\) and \(N\ge K M^2\),
\begin{equation}\label{eq:count}
 \log\frac{|\cB_M(N,2)|}{F_{M,N}}
  =-\frac{\binom{M}{4}}{2N^2}
   +O\!\left(\frac{M^{11/2}}{N^3}\right).
\end{equation}
\end{theorem}

Since \(M\le\sqrt{N/K}\), the error in \eqref{eq:count} is
\(O(N^{-1/4})\) uniformly. In particular,
\[
 \frac{|\cB_M(N,2)|}{F_{M,N}}\longrightarrow
 \begin{cases}
  1, & \text{if } N/M^2\to\infty,\\[2pt]
  \exp\!\bigl(-1/(48\lambda^2)\bigr),
       & \text{if } N/M^2\to\lambda\in(K,\infty).
 \end{cases}
\]
The first limit makes \(\alpha=2\) admissible in
Problem~23c~\cite{OC23c}. The second answers Question~10.1 of
Codex, Claude and Banica~\cite{CCB}.

The correction term in \eqref{eq:count} already appears in
\cite{CCB}. There the authors prove the expansion for
\(N\ge C_*M^2\log\log\log N\) and obtain the corresponding lower
bound for every sufficiently large fixed ratio \(N/M^2\).
Our estimate on the largest Gram atom gives the matching upper bound
for the full count at these ratios.

\newpage
\subsection*{The counting exponent}
Problem~23c in \emph{Optimization Constants in Mathematics}~\cite{OC23c}
asks for the smallest exponent \(\alpha\ge1\) for which a uniform
asymptotic formula with relative error \(o(1)\) holds whenever
\(t/n^\alpha\to\infty\). In our notation \(n=M\) and \(4t=N\), so the
condition is \(N/M^\alpha\to\infty\). The restriction \(\alpha\ge1\)
excludes ranges containing widths \(N<M\), where row orthogonality
is impossible. We write \(C_{23\mathrm{c}}\) for the infimum of the
admissible exponents, without assuming it is attained.

Lin~\cite[Theorem~2.2 and Corollary~2.3]{Lin} proved that
\[
 |\cB_M(N,2)|\sim F_{M,N}
 \qquad\text{whenever}\qquad
 \frac{N}{M^2\log(2\pi N)}\longrightarrow\infty .
\]
In particular, every fixed \(\alpha>2\) is admissible. Eriksson's
preprint~\cite{Eriksson}, listed provisionally in~\cite{OC23c},
states a two-sided estimate for \(t\ge1024n^2\log n\), or
\(N\ge4096M^2\log M\). These results and \cite{CCB} already imply
\(1\le C_{23\mathrm{c}}\le2\).

\emph{Theorem~\ref{thm:count} makes \(\alpha=2\) itself admissible.}
To see the distinction, write \(N=M^2x\). For fixed \(\eta>0\),
the condition at \(\alpha=2+\eta\) is \(x/M^\eta\to\infty\).
At \(\alpha=2\), \(x\) may tend to infinity arbitrarily slowly.
In this entire range \(\binom M4/(2N^2)\le1/(48x^2)=o(1)\),
so \eqref{eq:count} gives \(|\cB_M(N,2)|\sim F_{M,N}\).

\subsection*{The cubic and quadratic scales}
The classical approximation to the count is
\[
 A_{M,N}=2^{MN+(M-1)^2}(2\pi N)^{-M(M-1)/4}.
\]
For fixed \(M\), de Launey and Levin~\cite{dLL} proved that
\(|\cB_M(N,2)|\sim A_{M,N}\). As Davis~\cite[Section~1]{Davis}
explains, their argument yields this asymptotic for
\(N/M^{12}\to\infty\), and Canfield lowered the exponent to \(4\)
in unpublished work. Davis obtained the exponent \(3\) and showed
that a correction is necessary at the cubic scale.

Theorem~\ref{thm:count} gives the size of this correction for every
fixed \(\theta>0\). If \(N/M^3\to\theta\), then \(N/M^2\to\infty\) and
\[
 \frac{|\cB_M(N,2)|}{A_{M,N}}
 \sim\frac{F_{M,N}}{A_{M,N}}
 =\exp\!\left(-\frac{M(M-1)(2M-1)}{24N}\right)
 \longrightarrow e^{-1/(12\theta)}.
\]
For every \(\alpha<3\), such a sequence satisfies
\(N/M^\alpha\to\infty\), yet the ratio stays away from one.
Thus \(3\) is sharp for \(A_{M,N}\). The limit at
\(N/M^2\to\lambda>K\) likewise shows that \(2\) is sharp for
\(F_{M,N}\). Problem~23c allows further correction terms, so these
limits leave open the possibility that \(C_{23\mathrm{c}}<2\).
The condition \(N\ge KM^2\) still leaves \(N=M^2\) out of reach. Even an estimate for
\(\alpha=1\) would concern \(N/M\to\infty\), leaving the square
case \(N=M\) of the Hadamard conjecture outside its scope.

\subsection*{Outline of the proof}
The local Fourier estimates of \cite{CCB} count the extensions of a
prefix of rows that passes a regularity test. To bound the number of
matrices with an exceptional prefix, we expose half the columns.
Orthogonality then prescribes the Gram matrix of the remaining half.
Section~\ref{sec:atoms} bounds the largest probability of any such
Gram matrix by changing the column split in the induction of \cite{CCB}.

In Section~\ref{sec:proof} we sample successive rows uniformly from
the available extensions. The probability of a completed matrix
depends on its prefixes. We account for these probabilities exactly
and control the resulting correction by second moments of products
of four rows. Section~\ref{sec:bridge} gives a separate application of
Theorem~\ref{thm:atom} to collision probabilities and the two-row bridge.

\newpage
\section{Gram atoms at quadratic width}\label{sec:atoms}

Unless otherwise specified, sign entries are independent and uniform.
We use \(C,c\) for positive absolute constants that may vary from line to line.
For a \(k\times L\) sign matrix \(X\), put
\[
 d_k=\binom{k}{2},\qquad q_k(L)=\max_G\PP(XX^{\mathsf T}=G).
\]
The maximum includes singular \(G\). The diagonal of \(XX^{\mathsf T}\)
is deterministic. The entries above the diagonal form a sum of \(L\)
independent copies of \((v_iv_j)_{i<j}\), where \(v\) is a uniform sign column.

\begin{theorem}[Gram atoms]\label{thm:atom}
There is an absolute \(D\) such that, for \(k\ge 1\) and \(L\ge 200k^2\),
\[
 q_k(L)\le \exp(Dk^2)L^{-d_k/2}.
\]
More precisely, there is an absolute \(B\) such that for all \(L>100k^2\),
\begin{equation}\label{eq:barrier}
 E_k(L):=\log q_k(L)+\frac{d_k}{2}\log L
 \;\le\; k^2\left(B+\frac{100}{L/k^2-100}\right).
\end{equation}
\end{theorem}

The stronger bound \eqref{eq:barrier} allows the induction to approach
the cutoff \(L=100k^2\). In the step from \(k\) to \(k+1\) we split off
half the excess \(L-100k^2\), up to rounding. The remaining block then
lies within the range of the induction hypothesis.

\subsection*{The input recursion}
We recall the recursion immediately preceding the choice of parameters in
\cite[Section~6]{CCB}. Write \(L=L_1+L_2\). Choose positive integers \(r,p\),
with \(p\ge2\), \(rp\le L_1\), and put \(t=\lfloor p/2\rfloor\). If \(r\ge4k\),
\(c_2 r^{5/6}\le t\le r^2\) and \(rt\ge L_1/3\), then
\begin{equation}\label{eq:rec}
\begin{aligned}
 E_{k+1}(L)\le {}&
 (1-1/p)E_k(L)+E_k(L_2)/p\\
 &+\frac{k}{2}\log\frac{3C_3L}{L_1}
  +\frac{k(k-1)}{4p}\log\frac{L}{L_2}.
\end{aligned}
\end{equation}
Here \(c_2,C_3\) are absolute constants. Let \(X_1\) consist of the first \(L_1\) columns
of \(X\). For a matrix \(Z\) with columns \(z_j\), let \(\rho(Z)\) be
the integral of \(\prod_j|\cos(z_j\cdot\theta)|\) with respect to
normalized torus measure. Lemma~4.1 of \cite{CCB} gives
\[
 q_{k+1}(L)\le \|\rho(X_1)\|_p\,q_k(L)^{1-1/p}q_k(L_2)^{1/p}.
\]
Lemma~4.2 and Proposition~5.2 of the same paper give the moment bound
\(\|\rho(X_1)\|_p\le (C_3/(rt))^{k/2}\). Substituting this estimate
and using \(rt\ge L_1/3\) gives \eqref{eq:rec}.

\subsection*{Base heights}
For each fixed \(k\) one has \(q_k(L)=O_k(L^{-d_k/2})\). For \(k=1\) this is
immediate. Otherwise the off-diagonal column increment has covariance
\(I_{d_k}\), because distinct sign products have zero covariance. Its support
differences span \(\mathbb R^{d_k}\) and generate a full-rank sublattice of
\(\mathbb Z^{d_k}\). Thus its characteristic function has finitely many
modulus-one points on the torus. At each, its modulus is that near zero, which
has a Gaussian upper bound in a neighborhood by the covariance calculation. On
the complement its modulus is bounded away from one. Fourier inversion gives the
fixed-height claim. Increasing \(B\) covers any fixed finite collection of small
heights, uniformly over \(L\).

\subsection*{Choice of split and moment hypotheses}
Set \(b=A=100\). We prove \eqref{eq:barrier} by induction on the height,
simultaneously for all widths above the cutoff. For the step from \(k\) to
\(k+1\), take \(x'=L/(k+1)^2>b\) and write
\[
 x=L/k^2,\qquad \delta'=x'-b,\qquad \delta=x-b.
\]
If \(\delta'\le 4A/\log L\), then \(q_{k+1}(L)\le1\) gives
\[
 E_{k+1}(L)\le \frac{k(k+1)}4\log L\le (k+1)^2\frac{A}{\delta'},
\]
as required. Otherwise choose
\begin{equation}\label{eq:split}
\begin{gathered}
 L_1=\lfloor k^2\delta/2\rfloor,\qquad L_2=L-L_1,\\
 r=\max\{4k,\lceil L_1^{1/3}\rceil\},\qquad
 p=\lfloor L_1/r\rfloor,\qquad t=\lfloor p/2\rfloor.
\end{gathered}
\end{equation}
The choice of \(L_1\) in \eqref{eq:split} ensures that
\(0<L_1\le L/2\) and \(L_2/k^2-b\ge\delta/2\).
Thus the induction hypothesis applies at both widths in \eqref{eq:rec}.

We check the parameters uniformly in \(L\) for sufficiently large \(k\). If
\(x\le 2b\), then \(\delta>\delta'>4A/\log L\) and \(\log L\le2\log
k+\log(2b)\). If \(x>2b\), then \(\delta>b\). Thus \(L_1\gg k^2/\log k\), and
\(L_1\ge k^2\delta/3\).

When \(r=4k\), \(p\ge L_1/(5k)\) and \(t\gg k/\log k\),
eventually at least \(c_2r^{5/6}\). When \(r>4k\), \(L_1>(4k)^3\) and \(r\le
2L_1^{1/3}\). Hence \(p\ge k\) and \(t\ge L_1/(3r)\ge r^2/24\). In both cases
\(L_1/r\) tends to infinity uniformly, so the floors give \(rt\ge L_1/3\), while
\(L_1\le r^3\) gives \(t\le r^2\). This validates \eqref{eq:rec} and gives
\begin{equation}\label{eq:pbound}
 \frac{k^2}{p}\le
 \begin{cases}
 15k/\delta,&r=4k,\\
 k,&r>4k.
 \end{cases}
\end{equation}

\subsection*{Closing the inequality}
Since \(L_2/k^2-b\ge\delta/2\), the induction hypothesis bounds the
first line of \eqref{eq:rec} by
\[
 k^2(B+A/\delta)+\frac{k^2}{p}\frac{A}{\delta}.
\]
The second term is at most \(15Ak/\delta^2+Ak/\delta\) by
\eqref{eq:pbound}. Since \(L/L_1\le3(1+b/\delta)\), the first
logarithmic term in \eqref{eq:rec} is at most
\(C_0 k+(b/2)k/\delta\), where \(C_0=\tfrac12\log(9C_3)\).
The last term is at most \(k\). Indeed, for \(r=4k\), use
\(p\ge L_1/(5k)\) and \(\log(L/L_2)\le2L_1/L\) to bound it by
\(5k^3/(2L)\). For \(r>4k\), use \(p\ge k\) and
\(\log(L/L_2)\le\log 2\). Thus
\[
 E_{k+1}(L)-k^2(B+A/\delta)
 \le (C_0+1)k+(A+b/2)\frac{k}{\delta}+\frac{15Ak}{\delta^2}.
\]
On the other hand, \(\delta-\delta'=(2k+1)x'/k^2\), so
\[
\begin{aligned}
 (k+1)^2(B+A/\delta')-k^2(B+A/\delta)
 &\ge (2k+1)B+\frac{(2k+1)A}{\delta}
     +\frac{A k^2(\delta-\delta')}{\delta^2}\\
 &\ge 2Bk+\frac{2Ak}{\delta}+\frac{2bAk}{\delta^2}.
\end{aligned}
\]
Take \(B\) large enough to cover the base heights and satisfy
\(2B\ge C_0+1\). With \(A=b=100\), the other two coefficients satisfy
\[
 A+b/2=150\le200=2A,\qquad 15A=1500\le20\,000=2bA .
\]
This proves \eqref{eq:barrier}. For \(L\ge200k^2\) we may take
\(D=B+1\), which proves Theorem~\ref{thm:atom}.\qed

\newpage
\section{From Gram atoms to the counting formula}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}]
We may assume \(M\ge2\), since the result for \(M=1\) is exact.
We use the local estimates of \cite{CCB} and choose the absolute
constant \(K\) sufficiently large throughout.

\smallskip
\noindent\emph{Exceptional prefixes.}
For a uniform \(k\times N\) sign matrix, let \(O_{k,N}\) denote row
orthogonality and \(B_{k,N}\) the event that a prefix fails a test of
\cite[Definition~3.1]{CCB}. These tests are invariant under column sign
changes. Call a prefix \emph{good} if it passes the tests at its height.
The all-one row is good. By \cite[Lemma~3.2]{CCB}, for \(k\ge2\)
there are at most \(K_k=k(1+\log_2 k)(200k^2)^k\) tests through height \(k\).
Each test has an associated function \(f\) of a sign column with
\(0\le f\le1\) and mean \(\mu\ge1/128\). Failure implies that the
empirical mean of \(f\) is at most \(\mu/2\), hence at most \(\mu/2\)
on at least one of the two halves of the columns. For a fixed test
and half, Chernoff's inequality bounds this probability by
\(e^{-\mu N/16}\le e^{-N/2048}\). Once we expose this half,
orthogonality prescribes the Gram matrix of the other half. Thus
\[
 \PP(B_{k,N}\cap O_{k,N})\le 2K_k e^{-N/2048}q_k(N/2).
\]
For \(k\le M\) and \(K\ge400\), Theorem~\ref{thm:atom} applies at \(N/2\).
Dividing by the reference probability gives
\begin{equation}\label{eq:exceptional}
 \frac{\PP(B_{k,N}\cap O_{k,N})}{2^{-kN}F_{k,N}}
 \le 2K_k e^{-N/2048+Dk^2}
 \frac{(4\pi)^{d_k/2}}{2^{(k-1)^2}}
 \exp\!\left(\frac{k(k-1)(2k-1)}{24N}\right)
 \le e^{-cN}
\end{equation}
for an absolute \(c>0\), after increasing \(K\). Indeed, the positive
terms in the logarithm are \(O(k^2)\) and \(k^2\le N/K\).

\smallskip
\noindent\emph{Extension counts.}
Normalize the first row to all ones. For a good orthogonal prefix
\(H\) of height \(j\), let \(R(H)\) count sign rows orthogonal to \(H\).
For a set \(S\) of four row indices write
\(C_S(H)=\sum_{\ell=1}^N\prod_{i\in S}H_{i\ell}\). Set
\[
 V_j=2^{N+2j-1}(2\pi N)^{-j/2}e^{-j^2/(4N)},\quad
 a_j=\frac{\binom j3}{2N^2},\qquad
 b_j(H)=\frac{2}{N^4}\sum_{\substack{S\subseteq\{1,\ldots,j\}\\ |S|=4}}C_S(H)^2 .
\]
Thus \(2^N\prod_{1\le j<k}V_j=F_{k,N}\).
The local estimates of \cite[Propositions~1.1, 2.3 and 3.7,
Lemmas~3.4--3.5]{CCB} give \(R(H)>0\) and
\[
 \log\frac{R(H)}{V_j}=-a_j+b_j(H)+r_j(H),\qquad
 |r_j(H)|\le C\left(\frac{j^{9/2}}{N^3}+e^{Cj-cN/j}+e^{Cj\log N-cN}\right).
\]
Here the tests give the decay constant \(c_0=3/64\), so
\(c_0N\ge6j^2\) for large \(K\). The tails are uniformly small relative
to the positive central integral, so taking logarithms preserves their order.
Write
\(\varepsilon=M^{11/2}/N^3\). The sum of the error bounds over
\(1\le j<M\) is \(O(\varepsilon)=o(1)\), since \(CM-cN/M\le-cN/(2M)\),
\(N/M\ge\sqrt{KN}\) and \(M\log N=o(N)\).

Write \(c_\ell\) for the columns of \(H\). In the fourth-power expansion
below, terms with a single row index contribute \(jN^2\), and terms
with two pairs contribute \(3j(j-1)N^2\). Terms with exactly two
indices of odd multiplicity vanish by orthogonality. Hence
\[
 (3j^2-2j)N^2+24\sum_{|S|=4}C_S(H)^2
 =\sum_{\ell,m}(c_\ell\cdot c_m)^4
 \le j^2\sum_{\ell,m}(c_\ell\cdot c_m)^2=j^3N^2.
\]
Here \(\sum_{\ell,m}(c_\ell\cdot c_m)^2=\operatorname{tr}((HH^{\mathsf T})^2)=jN^2\).
It follows that
\[
 0\le b_j(H)\le a_j,\qquad
 D_{M,N}:=\sum_{1\le j<M}a_j=\frac{\binom M4}{2N^2}\le\frac{1}{48K^2}.
\]

\smallskip
\noindent\emph{First failure.}
Start with the all-one row, choose uniformly among the \(R(H_j)\)
extensions of the current good prefix \(H_j\), and stop at the first
failure or upon reaching height \(M\). Denote this law by \(Q\) and
the event of reaching \(M\) without failure by \(\mathcal A\).
A path first failing at height \(k\) has probability
\[
 \prod_{1\le j<k}R(H_j)^{-1}
 \le e^{D_{M,N}+O(\varepsilon)}\prod_{1\le j<k}V_j^{-1}.
\]
By column sign invariance there are at most
\(2^{(k-1)N}\PP(B_{k,N}\cap O_{k,N})\) such normalized paths.
Since \(D_{M,N}\) is bounded, \eqref{eq:exceptional} gives
\[
 Q(\text{first failure at }k)
 \le C\,\frac{\PP(B_{k,N}\cap O_{k,N})}{2^{-kN}F_{k,N}}
 \le C e^{-cN}.
\]
Summing over \(k\le M\) yields \(Q(\mathcal A^c)\le CM e^{-cN}\).

\smallskip
\noindent\emph{Counting surviving paths.}
Let \(G\) count the members of \(\cB_M(N,2)\) whose prefixes are all
good, allowing every first row. Each successful normalized path has
probability \(\prod_{1\le j<M}R(H_j)^{-1}\) and represents \(2^N\)
matrices. Weighting each path by the reciprocal of its probability,
as in \cite[Section~8]{CCB}, gives
\[
 \frac{G}{F_{M,N}}=\EE_Q\!\left[\mathbf1_{\mathcal A}
   \prod_{1\le j<M}\frac{R(H_j)}{V_j}\right]
 = e^{-D_{M,N}+O(\varepsilon)}\,
   \EE_Q[\mathbf1_{\mathcal A}e^L],
\]
where \(L=\sum_{1\le j<M}b_j(H_j)\) on \(\mathcal A\).
We set the integrands to zero on failed paths.

For each four-element set \(S\subseteq\{1,\ldots,M\}\),
let \(\widetilde C_S\) be its correlation if row \(\max S\) was sampled,
and zero otherwise. Given the history just before sampling that row \(x\),
\(\widetilde C_S/\sqrt N=x\cdot w\), where \(w\) is the product of the
other three rows, taken coordinatewise and divided by \(\sqrt N\).
This is a unit vector. Since the preceding prefix is good,
\cite[Proposition~3.7]{CCB} gives, on reaching this step,
\[
 \EE_Q\!\left[e^{\pm x\cdot w}\mid H_{\max S-1}\right]\le3e .
\]
Using \(t^2\le e^t+e^{-t}\) and averaging over the histories yields
\(\EE_Q\widetilde C_S^2\le6eN\). This bound requires no conditioning
on future success. Summing over the \(\binom j4\) sets of four rows
in each prefix gives
\[
 \EE_Q[\mathbf1_{\mathcal A}L]\le
 \frac{12e}{N^3}\sum_{1\le j<M}\binom j4
 =\frac{12e}{N^3}\binom M5=O(\varepsilon).
\]
On \(\mathcal A\), \(0\le L\le D_{M,N}\), so
\(0\le e^L-1\le e^{D_{M,N}}L\). Consequently
\[
 Q(\mathcal A)\le \EE_Q[\mathbf1_{\mathcal A}e^L]
 \le Q(\mathcal A)+e^{D_{M,N}}\EE_Q[\mathbf1_{\mathcal A}L]
 =1+O(\varepsilon).
\]
Since \(Q(\mathcal A^c)=o(\varepsilon)\), this gives
\(G=F_{M,N}e^{-D_{M,N}}(1+O(\varepsilon))\).
By \eqref{eq:exceptional} the remaining matrices contribute at most
\(e^{-cN}F_{M,N}\). Since \(D_{M,N}\) is bounded, adding this contribution
and taking logarithms gives \eqref{eq:count}.
\end{proof}

\newpage
\section{Collision probabilities and the two-row bridge}\label{sec:bridge}

Let \(P_{k,L}=\PP(XX^{\mathsf T}=YY^{\mathsf T})\) for independent
\(k\times L\) sign matrices \(X,Y\). To relate \(P_{k+2,L}\) to
\(P_{k,L}\), we use Theorem~\ref{thm:atom} to control row sums
conditional on a Gram collision.

\begin{lemma}[Collision scale]\label{lem:scale}
There is an absolute \(C\) such that for \(L\ge1\),
\[
 P_{k,L}\ge e^{-Ck^2}L^{-d_k/2}.
\]
For \(L\ge 200k^2\), also \(P_{k,L}\le q_k(L)\le e^{Dk^2}L^{-d_k/2}\).
\end{lemma}
\begin{proof}
Each off-diagonal Gram coordinate is integer-valued with variance \(L\). If
\(Z\) is one coordinate and \(U\) is independent uniform on \([-1/2,1/2)\), then
the disjoint unit intervals give \(h(Z+U)=H(Z)\). The Gaussian entropy bound
therefore gives \(H(Z)\le \tfrac12\log(2\pi e(L+1/12))\). Subadditivity gives
the corresponding sum over coordinates. For the mass function \(p\) of the
off-diagonal Gram vector \(G\), Jensen's inequality gives \(\sum
p^2=\EE[p(G)]\ge\exp(\EE\log p(G))=\exp(-H(G))\). The upper bound is \(\sum
p^2\le\max p\), followed by Theorem~\ref{thm:atom}.
\end{proof}

Conversely, let \(\phi\) be the one-column Gram characteristic function.
For \(L\ge2\), Fourier inversion with normalized torus measure gives
\[
 q_k(L)\le\int|\phi|^L\le\int|\phi|^{2\lfloor L/2\rfloor}
     =P_{k,\lfloor L/2\rfloor}.
\]

\begin{lemma}[Uniform row-sum atoms for typical blocks]\label{lem:block}
There are absolute \(C,c,K>0\) with the following property. If \(Z\) is a
uniform \(k\times\ell\) sign matrix and \(\ell\ge Kk^2\), then outside an event
of probability at most \(e^{-c\ell}\),
\[
 \max_z \PP_{\varepsilon}(Z\varepsilon=z)\le (C/\sqrt{\ell})^k
\]
for independent uniform column signs \(\varepsilon\).
\end{lemma}
\begin{proof}
Use the lattice \(\Lambda=(\pi/2)\{m\in\mathbb Z^k:\sum m_i\ \text{even}\}\),
and let \(h=\dist(\theta,\Lambda)\). With probability at least \(1-e^{-c\ell}\),
uniformly on the torus,
\begin{equation}\label{eq:decay}
 \ell^{-1}\sum_j \sin^2(z_j\cdot\theta)\ge c\min\{h^2,1\}.
\end{equation}
To see this near \(\Lambda\), take a unit vector \(w\). For a uniform sign
column \(v\), \(\EE(v\cdot w)^2=1\) and \(\EE(v\cdot w)^4\le3\). Paley--Zygmund
applied to the square gives \(\PP(|v\cdot w|\ge1/2)\ge3/16\).
Since \(\PP(|v\cdot w|>4)\le1/16\), we obtain
\(\PP(1/2\le |v\cdot w|\le4)\ge1/8\).
Chernoff and a \(1/(4\sqrt{k})\)-net of the unit sphere imply that for every
unit \(w\) a fixed positive fraction of the columns have \(1/4\le |z_j\cdot
w|\le17/4\). Here we use \(\norm{z_j}=\sqrt{k}\) to pass from the net
to the sphere. For \(0<h\le1/4\), choose a nearest \(\lambda\in\Lambda\)
and take \(w=(\theta-\lambda)/h\). Subtracting \(\lambda\) preserves
each phase modulo \(\pi\). On the indicated columns,
\(h/4\le|z_j\cdot(\theta-\lambda)|\le17h/4<\pi/2\), which proves
\eqref{eq:decay} locally.

For \(h\ge1/4\) the uniform-column expectation \((1-\prod_i\cos(2\theta_i))/2\)
is bounded below by a positive constant. Indeed round each coordinate to the
nearest multiple of \(\pi/2\). For an odd sum of the resulting grid indices the
product is nonpositive. Otherwise the rounded point \(\lambda\) lies in \(\Lambda\) and the
product is at most \(e^{-2\norm{\theta-\lambda}_2^2}\le e^{-1/8}\).
A net in the far set of mesh \(c_1/\sqrt{k}\), Chernoff for bounded variables, and the
\(\sqrt{k}\)-Lipschitz bound on the empirical mean give the bound away from \(\Lambda\).
Both nets have log size \(O(k\log(2k))\), so the failure probability
is at most \(e^{-c\ell}\) in the asserted range.

Fourier inversion, \(|\cos y|\le e^{-\sin^2(y)/2}\), and Gaussian
integration around the \(2^{2k-1}\) lattice points on the torus give
the bound \((C/\sqrt{\ell})^k+e^{-c\ell}\). Enlarging \(C\) proves the lemma.
\end{proof}

\noindent\emph{An alternative test for Section~\ref{sec:proof}.}
One may call a prefix good if it satisfies \eqref{eq:decay}
with constant \(c/2\). This implies the decay condition of
\cite[Definition~3.3]{CCB} on the Voronoi cell of the origin.
If a prefix fails this test, its first \(N/2\) columns must fail
\eqref{eq:decay} with constant \(c\), since all summands are
nonnegative. The preceding proof, a union bound over the prefixes
and conditioning on the first half then give
\(\PP(B_{k,N}\cap O_{k,N})\le k e^{-c'N}q_k(N/2)\)
for this choice of tests. The remaining argument is unchanged after
enlarging \(K\).

\begin{proposition}[Central bridge and two-row recurrence]\label{prop:bridge}
Let \(s\ge K k^2\) for a sufficiently large absolute \(K\), and write
\(c_j=4^{-j}\binom{2j}{j}\). For independent \(k\times s\) sign matrices
\(X,Y\), let \(C_{\mathrm{old}}\) denote Gram agreement. Given a split
\(s=u+v\), let \(S_{u,v}\) be the event that corresponding row sums
agree in each of the two blocks. If \(u,v\in[s/3,2s/3]\), then
\[
 \PP(S_{u,v}\mid C_{\mathrm{old}})\le C^k (c_uc_v)^k .
\]
Consequently,
\[
 P_{k+2,s}\le C^{k+1}s^{-k-1/2}P_{k,s}.
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:block} to both blocks of \(X\). Multiplying each column of
\(X\) by an independent sign preserves its law and its Gram. The good-block
condition \eqref{eq:decay} is invariant under these flips. Conditional on
\(X,Y\) with \(X\) good, the probability over these flips of matching the two
fixed block-sum vectors of \(Y\) is at most
\(C^k(uv)^{-k/2}\le (3C)^k s^{-k}\), since the flips in the two blocks
are independent. Averaging yields at most \(C^k s^{-k}P_{k,s}\)
for good \(X\) and Gram agreement. For bad \(X\), condition on \(X\) and require
\(Y\)'s Gram to agree. This contribution is at most \(e^{-cs}q_k(s)\), after
absorbing constants. By Theorem~\ref{thm:atom} and Lemma~\ref{lem:scale},
\[
 e^{-cs}q_k(s)\le e^{-cs+O(k^2)}P_{k,s}
 \le e^{-c's}P_{k,s}\qquad(s\ge Kk^2).
\]
For every fixed \(a>0\), \(e^{-as}=o(s^{-k-1/2})\) uniformly in
this range, since
\[
 \sup_{1\le k\le\sqrt{s/K}}\frac{(k+1/2)\log s}{s}
 \le \frac{\log s}{\sqrt{Ks}}+\frac{\log s}{2s}=o(1).
\]
Together with \(c_j\asymp j^{-1/2}\), this proves the central bound. The factor
\((c_uc_v)^k\) is exactly \(\PP(S_{u,v})\) without Gram conditioning.

For the recurrence, normalize the first added row to all \(+1\) in each replica
by column signs. The second added rows have to have the same plus count \(u\),
and one can permute columns in each replica to align the two blocks. Conditional
on the added rows, the old matrices are still independent uniform sign matrices.
The inner products of an old row with the two added rows give the sum
and difference of its two block sums. Thus matching both inner products
is equivalent to matching the two block sums. With
\(w_s(u)=2^{-s}\binom{s}{u}\), we obtain
\[
 P_{k+2,s}=P_{k,s}\sum_{u=0}^s
   w_s(u)^2\,\PP(S_{u,s-u}\mid C_{\mathrm{old}}).
\]
In the central range use the first part and \(\sum_u w_s(u)^2=c_s=O(s^{-1/2})\).
In the remaining range drop the block-sum constraints but retain
\(C_{\mathrm{old}}\). Hoeffding's inequality gives
\(\sum_{u\notin[s/3,2s/3]}w_s(u)^2\le2e^{-s/18}\). The uniform estimate above
with \(a=1/18\) absorbs this term and proves the recurrence.
\end{proof}

\section*{AI Acknowledgement}
ChatGPT Astra 6.3 was used to derive most of the results and to draft most of
this manuscript.

\bibliographystyle{unsrtnat}
\bibliography{hadamard}
\end{document}